\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=27mm,vmargin=26mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{18476A}
\usepackage[colorlinks,allcolors=ink,pdfauthor={YURI ODAGIRI},pdfsubject={Preprint},
pdftitle={Multiplicative Diophantine approximation for products of integer parts of rational powers}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\wt}[1]{\lvert #1\rvert_d}
\newcommand{\Lin}{\mathcal L}
\newcommand{\D}{\Delta}
\newcommand{\cM}{\mathcal M}
\newcommand{\htp}{\mathcal H}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\repo}{https://github.com/ixixi/floor-product-approximation/tree/paper-20261224}
\title{\bfseries Multiplicative Diophantine approximation for products of integer parts of rational powers}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 24 December 2026\\[2pt]\small \href{https://doi.org/10.5281/zenodo.25584556}{doi:10.5281/zenodo.25584556}\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
Let $A>1$ be a nonintegral rational number, $P_j=\fl{A^{3^j}}$ and $\theta_j=P_j/(P_1\cdots P_{j-1})^2$. For fixed distinct integers $e_i$ we study nonzero integer vectors $x$ with $|x_i|\le P_j^{\mu_i}$. Put $H=\max_i|x_i|$ and $B=\prod_i\max(1,|x_i|)$. We determine, relative to the nonnegative orthant, the interior of the region of exponents $\mu_i$ for which
$(B/H)|\sum_i x_i\theta_j^{e_i}|\ge P_j^{-o(1)}$ uniformly in $x$. The same region is the interior for eventual absence of exact relations. For floors the critical common bound $P_j^k$, where $k$ is the minimum gap between exponents, admits an exact relation at every stage. At the limit $\theta$ we obtain a multiplicative lower bound implying $w_d(\theta)=d$ for every $d\ge1$. Rotations by distinct nonzero integral powers of $\theta$ have absolute counting error $O_\eta(N^\eta)$ in boxes for every $\eta>0$. The strict inequalities and the limit results persist for positive integers $T_j$ with $\log(1+|T_j-A^{3^j}|)=o(3^j)$. We also obtain finite and limiting bounds for products whose exponents vary with the stage and may change order.
\par\smallskip
{\footnotesize\noindent\textit{2020 Mathematics Subject Classification.} 11J82, 11J87, 11K38.\par
\par}
\end{abstract}

\section{The finite and infinite problems}
Fix $A=a/b>1$ with coprime positive integers $a,b$ and $b>1$. Put
$X_j=A^{3^j}$ and $P_j=\fl{X_j}$, starting at $j=1$. We allow a fixed sequence of positive integers $T_j$ such that
\begin{equation}\label{small}
 \log(1+|T_j-X_j|)=o(3^j).
\end{equation}
Write
\[
 U_j=T_j/X_j,\qquad N_j=\prod_{1\le i<j}T_i,\qquad
 \theta_j=T_j/N_j^2,\qquad
 \Theta=A^3\left(\prod_{j\ge1}U_j\right)^{-2}.
\]
At stage $j$ put $p=T_j$. We write $\Theta=\Theta(T)$ and reserve $\theta$ for $\Theta(P)$. We assume no coprimality among the $T_j$.

Fix $h\ge2$ and distinct $e_1,\ldots,e_h\in\Z$. For $0\ne x\in\Z^h$ use
\[
 H=\max_i|x_i|,\quad B=\prod_i\max(1,|x_i|),\quad
 F_x(t)=\sum_i x_i t^{e_i},\quad W_x(t)=\frac BH|F_x(t)|.
\]
For nonempty $J\subseteq\{1,\ldots,h\}$ and real costs $u_i$ put
\[
 \Lin_J(u)=\sum_{i\in J}u_i-\max_{i\in J}u_i,\qquad
 d_J=\max_{i\in J}e_i-\min_{i\in J}e_i,\qquad k=\min_{i\ne l}|e_i-e_l|.
\]

Since $\theta_j$ is rational, exact relations limit the size of any coefficient box in which a positive lower bound can hold. For instance, if $e_\ell-e_i=k$, then
\[
 N_j^{2k}\theta_j^{e_\ell}-p^k\theta_j^{e_i}=0.
\]
Both coefficients have size comparable to $p^k$ by Lemma~\ref{tail}. For floors the common bound $p^k$ admits this relation at \emph{every} stage.
Indeed $P_{j+1}\ge P_j^3$, so $N_1^2=1\le P_1$ and
$N_{j+1}^2=N_j^2 P_j^2\le P_j^3\le P_{j+1}$. The next theorem describes how enlarging some coefficient bounds affects the others.

\begin{theorem}\label{main}
Fix $\mu_i\ge0$. Suppose
\begin{equation}\label{region}
 \Lin_J(\mu)<d_J\qquad (|J|\ge2).
\end{equation}
For every $\eta>0$, at all sufficiently large stages, simultaneously for every nonzero integer vector with $|x_i|\le p^{\mu_i}$,
\begin{equation}\label{finite}
 W_x(\theta_j)\ge p^{-\eta}.
\end{equation}
In particular, for every fixed $\epsilon,\eta>0$, \eqref{finite} holds throughout $1\le H\le p^{k-\epsilon}$. If an inequality in \eqref{region} is strictly reversed for $J$, for every sufficiently large $j$ there is a nonzero vector supported on $J$ in the box with $F_x(\theta_j)=0$. At equality for some $J$, a fixed common enlargement of the sides suffices for such a relation on $J$. Both converse statements hold for every real $A>1$ under \eqref{small}.
\end{theorem}

The region \eqref{region} is open relative to the nonnegative orthant. Its closure is given by the weak inequalities. Indeed, if $\mu$ satisfies them, then $(1-\delta)\mu$ satisfies the strict inequalities for $0<\delta<1$. If equality holds for some $J$, then $(1+\delta)\mu$ violates that inequality since $d_J>0$. Consequently \eqref{region} describes two relative interiors. One is that of the exponents for which \eqref{finite} holds for every $\eta>0$. The other is that of the exponents for which the box eventually contains no nonzero exact relation. Indeed the first property implies the second, and every neighbourhood of a boundary point contains boxes with exact relations at all sufficiently large stages. The common bound follows on taking $\mu_i=\max(0,k-\epsilon)$, since $d_J\ge (|J|-1)k$.

Only consecutive blocks in exponent order need checking. Filling the gaps in $J$ preserves $d_J$ and can only increase $\Lin_J$. For example, the exponents $(0,1,8)$ allow $(0.9,6.9,6.9)$ because $0.9<1$, $6.9<7$ and $0.9+6.9<8$.

\begin{theorem}\label{limit}
For each $\epsilon>0$ and all sufficiently large $H$,
\begin{equation}\label{infinite}
 W_x(\Theta)\ge H^{-\epsilon},\qquad
 |F_x(\Theta)|\ge H^{1-h-\epsilon}.
\end{equation}
The exponent $h-1$ in the second inequality is best possible. In particular $\Theta$ is transcendental and $w_d(\Theta)=d$ for every $d\ge1$.
\end{theorem}

Here $w_d(t)$ is the supremum of $w$ such that $0<|f(t)|<H(f)^{-w}$ for infinitely many $f\in\Z[X]$ of degree at most $d$, with maximum coefficient height $H(f)$.

\begin{theorem}\label{boxes}
Fix $s\ge1$ and distinct nonzero integers $r_1,\ldots,r_s$. Take $k$ to be the minimum gap in $\{0,r_1,\ldots,r_s\}$. Let $I$ consist of $N\ge1$ consecutive integers and let $J\subset[0,1)^s$ be a half-open axis-parallel box. Write
\[
 D(t;I,J)=\#\{m\in I:(\{mt^{r_i}\})_{i=1}^s\in J\}-N\operatorname{vol}(J).
\]
For every $\eta>0$,
\[
 |D(\theta_j;I,J)|\ll_\eta p^\eta\quad(N\le p^k),\qquad
 |D(\Theta;I,J)|\ll_\eta N^\eta.
\]
For each fixed $A,T,r_1,\ldots,r_s$ and $\eta$, the constants are uniform in $j,N,I,J$.
\end{theorem}

\paragraph{Previous work.}
Corvaja and Han\v{c}l \cite[Theorem~1]{CH} proved transcendence of
$\prod_n\bigl(\fl{\alpha^{a_n}}/\alpha^{a_n}\bigr)$ for real algebraic $\alpha>1$ having no positive power that is a Pisot number, when the increasing positive integer exponents satisfy $\liminf a_{n+1}/a_n>2$. This gives transcendence of $\theta$ since no positive power of $a/b$ is an algebraic integer, the ratio is $3$, and algebraicity of $\theta$ would imply algebraicity of the product.

For almost every $t>0$ the first inequality in \eqref{infinite} with $t$ in place of $\Theta$ follows from the strong extremality theorem of Kleinbock and Margulis \cite[(1.1M), Theorem~A]{KM}. Indeed, for each $i$ the functions $t^{e_\ell-e_i}$, $\ell\ne i$, are analytic and linearly independent together with $1$. When $|x_i|=H$, divide the form by $t^{e_i}$ and take $x_i$ as the integer constant term. The product height of the remaining vector is $B/H\le H^{h-1}$. Taking the loss in (1.1M) smaller than $\epsilon/(h-1)$ absorbs the fixed factor $t^{e_i}$ as $H$ grows. For the finitely many exceptional remaining vectors the constant term eventually dominates. This metric result leaves open the estimate at a prescribed $\Theta(T)$ and the uniform bounds at its rational stages.

For comparison, Wachs \cite[Theorem~1.1]{Wachs} gives $w_d(\xi)\le C d$, with $C$ independent of $d$, for finite transcendental values of Mahler functions at nonzero algebraic points inside the unit disk. The height convention agrees with ours. We use no functional equation for the product.

\paragraph{Proof strategy.}
Split $\theta_j$ into a rational factor from the initial product and a Laurent monomial in the last $L$ normalized factors. The logarithmic cost of clearing the initial denominators is small compared with $\log p$ when $L$ is large. On this fixed block the Subspace Theorem forces a lower bound for the order of certain minors relative to their degree. Differentiation gives an upper bound. Factors from earlier variables recover almost all the order lost by differentiating a later variable. The argument distinguishes the last column of exponents, which controls the coefficient region, from all earlier columns, which need only separate each pair by at least two. This gives a further result for products with varying exponents in Theorem~\ref{vary}.

\section{Products and passage to the limit}\label{analytic}

\begin{lemma}\label{tail}
Under \eqref{small}, $\sum_j|\log U_j|<\infty$, $\Theta>0$ and
\begin{equation}\label{identity}
 \theta_j=A^3 U_j\left(\prod_{i<j}U_i\right)^{-2},
 \qquad |\theta_j-\Theta|\ll_{A,T,R} R^{-3^j}
\end{equation}
for every $1<R<A$. For floors one may take $R=A$, so the error is $O_A(1/P_j)$. In either case $N_j^2\asymp p$.
\end{lemma}
\begin{proof}
The identity follows from $2\sum_{i=1}^{j-1}3^i+3=3^j$, including the empty sum. For the indicated $R$ we eventually have $|U_j-1|\le R^{-3^j}$. The right side is summable, and for $U$ near $1$ we have $|\log U|\le 2|U-1|$. All factors are positive. Since the bound on the deviations cubes at each step, its tail starting at $j$ is eventually at most $2R^{-3^j}$. This bounds the change in the logarithm of the partial product, and exponentiation gives \eqref{identity}. The last assertion follows from $\theta_j\to\Theta>0$.
\end{proof}

\begin{proof}[Proof of the converse in Theorem~\ref{main}]
Restrict to $J$, put $u=\max_{i\in J}\mu_i$ and divide the form by $\theta_j^{\min_{i\in J}e_i}$. For integers $0\le x_i\le Cp^{\mu_i}$ with $C\ge1$ there are at least $C^{|J|}p^{\sum_{i\in J}\mu_i}$ vectors. The values lie in an interval of length $O(Cp^u)$ on the grid $N_j^{-2d_J}\Z$. By Lemma~\ref{tail} their number is $O(Cp^{u+d_J})$ with the implied constant independent of $C$. Take $C=1$ under strict reversal and a sufficiently large fixed $C$ at equality. Subtract two vectors with the same value.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{limit} from Theorem~\ref{main}]
Take $R=A$ for floors and $R=(A+1)/2$ otherwise, so $R\le A\le R^2$. Choose the first stage with $Y=R^{3^j}\ge H^{h+2}$. For large $H$ it lies beyond any prescribed initial segment and
\[
 Y\le H^{3(h+2)},\qquad H^2\le Y/2\le p\le 2Y^2\le H^D,
 \qquad D=6(h+2)+1.
\]
Here $T_j/X_j\to1$. Consequently $H\le p^{k-1/2}$. Each $t^{e_i}$ has bounded derivative near $\Theta>0$, also for negative $e_i$. Since $B\le H^h$,
\[
 |W_x(\theta_j)-W_x(\Theta)|\ll B/Y\le H^{-2}.
\]
Set $\delta=\min(\epsilon/2,1)$ and use \eqref{finite} with loss $\delta/D$. The resulting $H^{-\delta}-O(H^{-2})$ exceeds $H^{-\epsilon}$ eventually. This proves both inequalities.

An exact relation would persist under multiplication of the vector by any positive integer. Hence the powers are rationally independent and consecutive powers give transcendence. The $(L+1)^h$ vectors in $\{0,\ldots,L\}^h$ have distinct values in an interval of length $O(L)$. Two consecutive values differ by $O(L^{1-h})$. The heights $H\le L$ of the resulting difference vectors are unbounded since the nonzero differences tend to zero. As $L^{1-h}\le H^{1-h}$, every $w<h-1$ gives $0<|F_x(\Theta)|<H^{-w}$ for infinitely many vectors. For $e_i=i-1$ and $h=d+1$ this and \eqref{infinite} give $w_d(\Theta)=d$.
\end{proof}

\section{Arithmetic of a fixed block}\label{arithmetic}

For a fixed $L\ge2$ let $d_\nu=3^\nu$ for $0\le\nu<L$, $Q=3^{L-1}$ and
\[
 M=3^n\log A,\qquad y_\nu=U_{n+\nu},\qquad n\longrightarrow\infty.
\]
Use indeterminates $Y=(Y_0,\ldots,Y_{L-1})$, $X=Y-\mathbf1$, the ring
$R_0=\Q[Y]$ and its field of fractions $K$. A monomial of multi-index $\gamma$ has weight $\wt{\gamma}=\sum_\nu d_\nu\gamma_\nu$.
For a nonzero polynomial $f$, write $D(f)$ for its largest weight in $Y$ and $\rho(f)$ for its least weight in $X$. Both are additive on products by taking the respective extreme homogeneous parts. Extend by subtraction to $K$ and put $D(0)=-\infty$, $\rho(0)=+\infty$. Translation preserves the filtration by largest weight. In particular $\rho(f)\le D(f)$ for nonzero polynomials.

\paragraph{The external input.}
Let $S=\{\infty\}\cup\{q:q\mid ab\}$ with $q$ prime, $|q|_q=q^{-1}$ and the usual real absolute value. For a nonzero rational vector $u$ let $\htp(u)=\prod_v\max_i|u_i|_v$ over all places. We use the $S$-integer Subspace Theorem \cite[Theorem~2.3$'$]{Bilu} as follows. Take a sequence of $m$-tuples of $S$-integers with $\log\htp(u)=O(M)$ and no fixed nontrivial rational linear relation on any infinite subsequence. For each $v\in S$ fix a basis of rational linear forms $L_{i,v}$. Then
\begin{equation}\label{st}
 \liminf_{n\to\infty}\frac1M\sum_{v\in S}\sum_{i=1}^m
    \log|L_{i,v}(u)|_v\ge0.
\end{equation}
Indeed a loss of $\xi M$ for any $\xi>0$ on a subsequence gives a product at most $\htp(u)^{-\epsilon}$ for a sufficiently small fixed $\epsilon>0$. One of finitely many proper rational subspaces would contain infinitely many terms. For $m=1$ the product formula suffices. Fixed common denominators can be cleared at cost $O(1)$ in the sum. Throughout, $\log 0=-\infty$.

For any chosen sequence of rational tuples we may pass to a subsequence on which each rational polynomial either vanishes eventually or vanishes only finitely often. Enumerate the polynomials, successively retain an infinite set on which the next zero test is constant, and take a diagonal subsequence. All relations used below are eventual relations on one such subsequence. For any fixed finite-dimensional space of tests we can discard a finite initial segment to impose a basis of its relations simultaneously.

\begin{lemma}\label{generic}
For each $0\ne f\in R_0$, $f(y)\ne0$ for all sufficiently large $n$.
\end{lemma}
\begin{proof}
Suppose a fixed relation holds on an infinite subsequence and make the preceding selection for $y$. For every fixed $\gamma$, \eqref{small} and integrality of the $T_i$ imply
\begin{align}
 \log|(y-\mathbf1)^\gamma|_\infty&\le-\wt{\gamma}M+o(M),\nonumber\\
 \log|y^\gamma|_q&\le \wt{\gamma}\,3^n v_q(a/b)\log q\qquad(q\mid ab).\label{places}
\end{align}
The $y_\nu$ are $S$-integers of logarithmic height $O_L(M)$.

In the space of polynomials of ordinary degree at most $m$, quotient by the eventual relations. For bases of the quotient chosen from the $Y$-monomials write $l_Y,h_Y$ for the minimum and maximum total weight. Define $l_X,h_X$ using $X$-monomials. Taking bases in increasing weight gives $l_Y=l_X$, since translation preserves each filtered span even with the ordinary degree cutoff.

Use the evaluations of any one basis as coordinates in \eqref{st}. Their heights are $O_m(M)$ on the logarithmic scale and the selection excludes fixed relations on infinite subsequences. At $q\mid a$ take a minimum $Y$-basis, at $q\mid b$ a maximum $Y$-basis and at infinity a maximum $X$-basis. The changes of basis are fixed rational matrices. With $\beta=\log b/\log A>0$, \eqref{places} gives
\[
 0\le (1+\beta)l_Y-\beta h_Y-h_X
    =-\beta(h_Y-l_Y)-(h_X-l_X)\le0.
\]
In each monomial system all bases have the same weight. Express any nonbasis monomial in a fixed basis. Every basis element occurring with nonzero coefficient can be exchanged for that monomial, so has its weight. The relations therefore split by weight in each system.

As $m$ is arbitrary, the ideal of eventual relations is stable under both
$Y_\nu\mapsto z^{d_\nu}Y_\nu$ and $Y_\nu\mapsto 1+z^{d_\nu}(Y_\nu-1)$ for $z\in\Q^\times$. Composing with the inverse scaling gives translations by $(1-z^{d_\nu})_\nu$. These vectors span $\Q^L$ since $\sum_\nu c_\nu(1-z^{d_\nu})$ can vanish identically only if every $c_\nu=0$. The ideal consequently contains all integer translates of any one relation along $L$ independent directions. If a nonzero relation of least total degree existed, its differences in these directions would be zero polynomials. A polynomial in characteristic zero invariant under these translations is constant, a contradiction.
\end{proof}

\subsection{The order contributed by a linear form}
Write vectors $u,z$ as columns and linear forms $g$ as rows. For Laurent monomials $v_i$ in $Y$, let $\mathcal T u$ have first entry $\sum_i(v_i/v_1)u_i$ and all other entries unchanged. For a basis $u_1,\ldots,u_r$ of $V\subset K^h$, write $U$ for the matrix with rows $u_i^{\mathsf t}$. Its transform is $U\mathcal T^{\mathsf t}$. Clear denominators in the array of maximal minors of $U$ and divide out the polynomial gcd. The resulting primitive array $f$ is unique up to a rational constant. Write $\mathcal T f$ for the induced action on the exterior power, with no further rescaling. Put
\begin{equation}\label{delta}
 m_c(f)=\min_{|I|=r}\left(\rho((\mathcal T f)_I)+\sum_{i\in I}c_i\right),
 \qquad \D_c(V)=m_c(f)-D(f),\qquad D(f)=\max_I D(f_I).
\end{equation}
For the zero space the empty minor is $1$ and $\D_c(0)=0$.

\begin{proposition}\label{lower}
Suppose $0\ne z\in\Z^h$ varies with the block, $\log\max_i|z_i|=O(M)$ and for fixed integers $c_i$,
\begin{equation}\label{bounds}
 \log|(\mathcal T(y)z)_i|\le c_i M+o(M).
\end{equation}
After the subsequence selection for $(y,z)$ let $\cM$ consist of the $g\in R_0^h$ with $g(y)\cdot z=0$ eventually. Then $V=(K\cM)^\perp$ has dimension $r\ge1$ and $\D_c(V)\ge0$.
\end{proposition}

By Lemma~\ref{generic}, $\cM=(K\cM)\cap R_0^h$, since one can cancel a fixed nonzero polynomial after evaluation. In particular $r=0$ would force $z=0$ eventually. We first record two facts for the proof.

\begin{lemma}[Successive pivot ideals]\label{gcd}
Let $f$ be the primitive array of $V$. Order the columns outside a nonzero minor as $I=(i_1,\dots,i_s)$, where $s=h-r$ and $f_{I^c}\ne0$. Among polynomial rows annihilating $V$ and zero in columns $i_1,\ldots,i_{j-1}$, let $G_j$ be the gcd of the entries in column $i_j$. Then $\prod_j G_j$ equals $f_{I^c}$ up to a rational unit.
\end{lemma}
\begin{proof}
Let $D_j$ be the gcd of the minors in $f$ avoiding $i_1,\dots,i_j$. Thus $D_0=1$, $D_s=f_{I^c}$ up to units, and $D_{j-1}\mid D_j$. For any permitted row $g$ and any ordered minor $f_A$ avoiding the first $j-1$ columns of $I$,
\[
                 D_j\mid g_{i_j}f_A.
\]
Indeed, if $i_j$ occurs in $A$, expand the annihilating relation in that column. Each other term is an entry of $g$ times a minor in which this column has been replaced. It either vanishes or uses a minor avoiding all $j$ columns. Taking the gcd over $A$ shows that $D_j/D_{j-1}$ divides every possible entry.

Conversely, for $A$ avoiding all $j$ columns the cofactor relation on $A\cup\{i_j\}$ has entry $\pm f_A$ at $i_j$ and vanishes in all earlier selected columns. Each coefficient is divisible by $D_{j-1}$. Dividing gives polynomial rows whose entries at $i_j$ have gcd $D_j/D_{j-1}$. This proves the formula by telescoping.
\end{proof}

Let $R_{\le t}$ consist of polynomials with $D\le t$, $B_t=\dim_\Q R_{\le t}$, with $B_t=0$ for $t<0$. For integral $t\ge0$, $B_t\asymp(t+1)^L$ by bounding the simplex by boxes, and $B_t-B_{t-1}=O((t+1)^{L-1})$ by fixing all but the weight-one variable. For fixed integers $a\ge0$,
\begin{equation}\label{shift}
 \sum_{t=0}^N(B_t-B_{t-a})=a B_N+O((N+1)^{L-1}).
\end{equation}
We also need a dimension estimate for a finite family of nonzero polynomials $u_i$ of gcd one. Writing $a_i=D(u_i)$, we have
\begin{equation}\label{two}
 \dim\sum_i u_i R_{\le t-a_i}\ \ge\ B_t-O((t+1)^{L-2}).
\end{equation}
For a general gcd $g$ replace $B_t$ by $B_{t-D(g)}$. This follows by induction, with equality for one generator. When adjoining $u$ to a family of gcd $g$, the intersection with the new summand consists of multiples of $\operatorname{lcm}(g,u)$ and hence has dimension at most $B_{t-D(\operatorname{lcm}(g,u))}$. Put $d=D(\gcd(g,u))$, $a=D(g)-d$, $b'=D(u)-d$, $v=t-d$. The additional loss is at most
\[
 B_v-B_{v-a}-B_{v-b'}+B_{v-a-b'}\le ab'(t+1)^{L-2}.
\]
Indeed, subtracting $b'$ from the weight-one exponent cancels all monomials in the shell $v-a<\wt{\gamma}\le v$ with $\gamma_0\ge b'$. For the rest, fix $\gamma_0$, the total weight and all exponents except $\gamma_0,\gamma_1$. These determine $\gamma_1$. This proves \eqref{two} without choosing coprime pairs.

\begin{proof}[Proof of Proposition~\ref{lower}]
Take an integer $N_0$ above all $c_i$ and above $M^{-1}\log\max_i|z_i|$ on a tail. Set $b_i=N_0-c_i$ and $s=h-r$. For a large fixed integer $N$, work in
\[
 R_{\le N}^h/\cM_N,\qquad
 \cM_N=\cM\cap R_{\le N}^h,\qquad
 b(N)=\dim_\Q\cM_N=sB_N+O((N+1)^{L-1}).
\]
The upper bound follows from injective projection to $s$ columns. For the lower bound take polynomial multiples of $s$ fixed independent relations with degrees of the multipliers at most $N-O(1)$. Evaluate any fixed quotient basis by $g\mapsto g(y)\cdot z$. These are $S$-integers after fixed scaling, of logarithmic height $O_N(M)$. The selection for $(y,z)$ rules out fixed rational relations on infinite subsequences. Every other fixed quotient basis gives an admissible system in \eqref{st}.

At each finite place take the same quotient basis, selecting independent classes of $Y^\gamma\mathbf e_i$ in increasing order of weight $\wt{\gamma}$. At infinity we will select from another spanning family, in decreasing order of its assigned weights. All ties are resolved once for each $N$. Let $R_f(t)$ be the rank of the finite family through weight $t$, and $R_\infty(t)$ the codimension of the span of the real family of weight strictly greater than $t$. These are exactly the numbers of selected basis elements of weight at most $t$ in the two systems.

\emph{Finite places.}
The common choice of basis is useful even though each $q\mid b$ has a negative coefficient in \eqref{places}. Summing first over all $q\mid ab$ gives
$\sum_{q\mid ab}v_q(a/b)\log q=\log A>0$,
so each retained position contributes at most $\wt{\gamma}M$. This differs from the two extremal bases in Lemma~\ref{generic}.

In Lemma~\ref{gcd} choose $I^c$ of degree $D(f)$. A row of $\cM_t$ vanishing in all selected columns is zero, since the remaining columns form a basis. Successively setting selected entries to zero gives quotient spaces of dimension at most $B_{t-a_j}$, where $a_j=D(G_j)$. Hence for $0\le t\le N$,
\begin{equation}\label{finrank}
 R_f(t)=hB_t-\dim\cM_t\ge hB_t-\sum_{j=1}^s B_{t-a_j},
 \qquad \sum_j a_j=D(f).
\end{equation}

\emph{Real place.}
Multiply the first row of $\mathcal T$ by a monomial $Y^\beta$ clearing all negative powers. Denote the polynomial matrix by $T^*$, with first row $\tau$, and put $C_0=\max_i D(\tau_i)$. In addition to $X^\gamma\mathbf e_i$ for $\wt{\gamma}\le N$, use $X^\gamma\tau$ for $\wt{\gamma}\le N-C_0$. Assign $X^\gamma\tau$ and $X^\gamma\mathbf e_i$ for $i>1$ weight $\wt{\gamma}+b_i$, with $i=1$ for $\tau$. Give $X^\gamma\mathbf e_1$ weight $\wt{\gamma}$. At weight $w$ the log absolute value is at most $(N_0-w)M+o(M)$ by \eqref{places} and \eqref{bounds}, since $y^\beta\to1$.

For $0\le t\le N-C_1$, with $C_1$ a sufficiently large fixed constant, the quotient of $R_{\le N}^h/\cM_N$ by the span of the real positions of weight greater than $t$ is spanned by the rows of $T^*$ times $X^\gamma$ with $\wt{\gamma}+b_i\le t$. Indeed $\tau_1=Y^\beta=1+\text{terms of positive weight in }X$. Express $X^\gamma\mathbf e_1$ using $X^\gamma\tau$, the other coordinate rows and terms in the first coordinate of strictly higher weight. Descending induction from weight $t$ gives the claim if $C_1\ge C_0$.

Choose $I^c$ attaining $m_c(f)$. Apply Lemma~\ref{gcd} to $T^*V$ with complementary columns $I$, and write $G'_j$ for the resulting gcds. Clearing the row preserves the order of each nonzero minor. Dividing out a polynomial common factor can only decrease this order. Thus, for $a'_j=\rho(G'_j)+b_{i_j}$,
\begin{equation}\label{complement}
 \sum_j a'_j\le \rho((\mathcal T f)_{I^c})+\sum_{i\in I} b_i
          =\sum_i b_i-rN_0+m_c(f).
\end{equation}
We claim that
\begin{equation}\label{realrank}
 R_\infty(t)\le\sum_i B_{t-b_i}-\sum_{j=1}^s B_{t-a'_j}+O((t+1)^{L-2}).
\end{equation}
The first sum counts the low positions just exhibited. To count relations among them, fix $j$ and polynomial rows $g$ annihilating $T^*V$, vanishing at the preceding selected columns, with entries $G'_j u_i$ at $i_j$ where the $u_i$ have gcd one. A finite family suffices by the cofactor construction. For $m=t-a'_j\ge0$, multiply these rows by polynomials as in \eqref{two}. The entries at $i_j$ contain $G'_j$ times a space of dimension at least $B_m-O((m+1)^{L-2})$ in $R_{\le m}$. Truncation to the low positions is injective on these entries, since for every nonzero $w$ in that space
\[
 \rho(G'_jw)+b_{i_j}\le \rho(G'_j)+m+b_{i_j}=t.
\]
Every resulting row $g$ yields a relation $gT^*\in\cM_N$. Indeed $gT^*$ annihilates $V$, and all entries of $g$ have degree at most $t+O(1)$, so increasing $C_1$ ensures that they fit the cutoff $N-C_0$. The low parts of these relations vanish modulo the high positions. Choose lifts of a basis in each selected column. Independence follows by inspecting the first selected column occurring in any proposed dependence. This proves \eqref{realrank}.

\emph{Comparison.}
Let $E_f,E_\infty$ denote the total weights of the two selected bases. Since they have the same cardinality $m_N=hB_N-b(N)$,
\begin{align*}
 E_\infty-E_f
 &=\sum_{t=0}^{N+\max b_i}\bigl(R_f(t)-R_\infty(t)\bigr)\\
 &\ge \left(\sum_j a_j+\sum_i b_i-\sum_j a'_j\right)B_N-O((N+1)^{L-1})\\
 &\ge \bigl(D(f)+rN_0-m_c(f)\bigr)B_N-O((N+1)^{L-1}).
\end{align*}
The first inequality uses \eqref{shift}, \eqref{finrank} and \eqref{realrank}. On the last bounded number of levels $R_f(t)\ge rB_N-O((N+1)^{L-1})$ by monotonicity, and $R_\infty(t)\le m_N=rB_N+O((N+1)^{L-1})$. The second inequality uses \eqref{complement}. With $N$ fixed, \eqref{st} gives $0\le m_N N_0+E_f-E_\infty$ on letting $M\to\infty$. Divide by $B_N$ and let $N\to\infty$ to obtain $0\le m_c(f)-D(f)$.
\end{proof}

\section{A differential bound for the minors}\label{geometry}
The differential argument works for every $L\ge1$, including a single variable. We prove the bound for Laurent monomials
\[
 v_i=\prod_{\nu<L}Y_\nu^{a_{i\nu}},\qquad e_i=a_{i,L-1}.
\]
Assume that $|a_{i\nu}-a_{t\nu}|\ge2$ for $i\ne t$ and $\nu<L-1$. The ordering may change from column to column. The last column is unrestricted and determines the spreads $d_J$ in the hypothesis below. For Theorem~\ref{main} we use
\[
 Z=Y_{L-1}\prod_{\nu<L-1}Y_\nu^{-2},\qquad v_i=Z^{e_i}.
\]
For real costs $c_1\le0$, $c_i\ge0$ for $i>1$, put $b_i^*=c_i$ for $i>1$ and take $b_1^*>\max_{i>1}c_i$.

\begin{proposition}\label{upper}
Suppose $\sum_i c_i\le0$ and $\Lin_J(b^*)\le Qd_J$ for every $|J|\ge2$. Then every $r$-dimensional $V\subset K^h$ satisfies
\[
                  \D_c(V)\le r(h-r)/2.
\]
\end{proposition}

\begin{proof}
Write $\partial_\nu=Y_\nu\partial/\partial Y_\nu$ and
$\nabla_\nu=\partial_\nu+\operatorname{diag}(a_{1\nu},\ldots,a_{h\nu})$.
We have $\nabla_\nu\mathcal T=\mathcal T\nabla_\nu$ since
$\partial_\nu(v_i/v_1)=(a_{i\nu}-a_{1\nu})v_i/v_1$.

\emph{Invariant spaces.}
If every $\nabla_\nu$ preserves $V$, then $W=\operatorname{diag}(v_i)V$ is stable under all $\partial_\nu$. Normalize a row basis of $W$ on pivot columns. Its derivatives belong to $W$ and vanish on those columns, so are zero. Thus the normalized matrix is constant over $\Q$. The nonzero minors for $V$ are proportional, with a common factor, to constants times $\prod_{i\in I}v_i^{-1}$. Clearing monomials and taking out the gcd gives monomial primitive minors.

If $W$ is not contained in the hyperplane of coordinate sum zero, the transformed space at $\mathbf1$ has a nonzero minor using column $1$. Indeed the diagonal monomials are units there and the first transformed coordinate is the coordinate sum. This minor has order zero and cost at most $\sum_i c_i\le0$. Thus $\D_c(V)\le0$.

Otherwise the columns of the constant matrix sum to zero. Let $D_*$ be the spread of $\sum_{i\in I}e_i$ over its column bases. The last-variable exponents in the primitive minors have spread $D_*$ and are nonnegative, so $D(f)\ge QD_*$. We need a low-cost basis avoiding $1$.

Choose a minimally dependent set of columns $J_1$, remove it and project the remaining columns modulo its span. Their images still sum to zero. Repeat to exhaustion, allowing a singleton for a zero column. In each block $J_l$, removing any one column leaves a basis for the block span in the relevant quotient. Lifting successively, the union of all these choices is a column basis. Omitting in every block a largest or a smallest exponent gives two bases whose sums differ by $\sum_l d_{J_l}$, so $D_*\ge\sum_l d_{J_l}$. Omitting a largest cost in each block avoids column $1$ and costs
\[
             \sum_l\Lin_{J_l}(b^*)\le Q\sum_l d_{J_l}\le QD_* .
\]
Its minor is unchanged by $\mathcal T$ and has order zero. This proves $\D_c(V)\le0$ in the remaining invariant case as well.

\emph{A change of dimension.}
Otherwise let $\nu$ be the first index for which $\nabla=\nabla_\nu$ fails to preserve $V$ and put $q=3^\nu$. The map $u\mapsto\nabla u\bmod V$ on $V$ is $K$-linear by the product rule. With $\ell\ge1$ its rank, let
\[
 V_-=\{u\in V:\nabla u\in V\},\qquad V_+=V+\nabla V,\qquad
 \dim V_\pm=r\pm\ell .
\]
Take a basis $u_i$ with wedge $f$. In $K^h\oplus K^h$ wedge the $2r$ rows
\[
 (u_i,\nabla u_i)\quad (1\le i\le r),\qquad (0,u_i)\quad(1\le i\le r)
\]
and retain the component $G$ with $r-\ell$ left and $r+\ell$ right columns. Here we display the basis vectors as rows. A basis change $U\mapsto SU$ multiplies the stacked matrix on the left by
$\left(\begin{smallmatrix} S&\partial_\nu S\\0&S\end{smallmatrix}\right)$,
so $G$ is multiplied by $(\det S)^2$.

Choose the first $r-\ell$ vectors to span $V_-$. The lower rows then clear the entire right block of the first $r-\ell$ rows. The remaining right wedge is
\[
 \nabla u_{r-\ell+1}\wedge\cdots\wedge\nabla u_r\wedge
 u_1\wedge\cdots\wedge u_r .
\]
It is nonzero since the derivatives are independent modulo $V$, and it represents $V_+$. The left wedge represents $V_-$. Thus for primitive arrays $f_\pm$,
\begin{equation}\label{wedge}
                G=C f_-\otimes f_+,\qquad C\in K^\times .
\end{equation}
Whenever we normalize on pivot columns $I$, the normalized entries are ratios of minors and the wedge is restored by multiplying by $f_I^2$.

At each irreducible $\pi$ choose a unit minor. The corresponding normalized entries and their derivatives are integral at $\pi$ by the quotient rule. The primitive arrays in \eqref{wedge} each have a unit entry there, giving $C\in R_0$. Choosing instead a pivot of degree $D(f)$ gives entries of degree at most zero. The logarithmic derivative operator $\partial_\nu$ cannot increase $D$. Therefore
\begin{equation}\label{deg}
 D(C)+D(f_-)+D(f_+)\le2D(f).
\end{equation}

For each $j<\nu$ normalize at a minor which is a unit at $Y_j$. In a row $u$ with pivot $i$, invariance gives $\nabla_j u=a_{ij}u$ by comparing pivot entries. Each nonzero nonpivot entry $u_t$ is $Y_j^{a_{ij}-a_{tj}}$ times a rational function independent of $Y_j$, by differentiating the quotient. Regularity at $Y_j=0$ makes the exponent nonnegative. Since $j<\nu\le L-1$, the separation hypothesis makes it at least $2$.

Subtract $a_{i\nu}u$ from the differentiated right row using the corresponding lower row. Pivot entries disappear and $\partial_\nu$ preserves divisibility by $Y_j^2$ since $\nu\ne j$. Every nonzero determinant term in $G$ uses $r+\ell$ right columns. The lower $r$ rows use $r$ of them, leaving exactly $\ell$ entries from the differentiated rows. Hence $Y_j^{2\ell}$ divides every component after restoring the unit pivot factor. Primitivity in \eqref{wedge} gives $Y_j^{2\ell}\mid C$. These factors have order zero at $\mathbf1$, and the remaining polynomial has degree at least its order. Thus
\begin{equation}\label{recovery}
 D(C)-\rho(C)\ge 2\ell\sum_{j<\nu}3^j=\ell(q-1).
\end{equation}
This is the only use of separation in earlier columns. For powers of $Z$ it comes from the coefficient $-2$.

Transform both copies by $\mathcal T$, which commutes with $\nabla$, and write $\widetilde G$ for the result. Normalize on columns $I$ attaining $m_c(f)$ in \eqref{delta}. In the row with pivot $i$ an entry in column $t$ has order at least $c_i-c_t$ by exchanging columns in the minimizing minor. Since $\partial_\nu=(1+X_\nu)\partial/\partial X_\nu$, differentiation lowers order by at most $q$ on polynomials. The quotient rule gives the same bound on $K$, even if a pivot denominator vanishes at $\mathbf1$.

Write $c(J)=\sum_{i\in J}c_i$. Every nonzero term counts the pivot costs twice and uses $\ell$ differentiated entries. Restoring the pivot factor gives
\[
 \rho(\widetilde G_{I_-,I_+})\ge
 2\rho((\mathcal T f)_I)+2c(I)-c(I_-)-c(I_+)-\ell q.
\]
Add the two selected costs and minimize over $I_-,I_+$ to get
\begin{equation}\label{order}
 \rho(C)+m_c(f_-)+m_c(f_+)\ge 2m_c(f)-\ell q .
\end{equation}
The left side is the minimum on the tensor in \eqref{wedge}, since its two column sets are chosen independently.

Combining \eqref{deg}--\eqref{order} leaves a loss of only $\ell$,
\begin{equation}\label{step}
 2\D_c(V)\le \D_c(V_-)+\D_c(V_+)+\ell .
\end{equation}
Both $\mathcal T$ and its inverse have entries of nonnegative order, hence preserve the minimum order of a minor array. Consequently $\D_c(V)\le h\max_i|c_i|$. For $\alpha>1/2$, subtract $\alpha r(h-r)$ from $\D_c(V)$. At a positive adjusted value the invariant case is excluded. By \eqref{step} at least one neighbor increases this value by at least $\alpha\ell^2-\ell/2\ge\alpha-1/2$. Iterating contradicts boundedness. Let $\alpha\downarrow1/2$.
\end{proof}

\section{From the two bounds to the coefficient region}\label{assembly}
\begin{proof}[Proof of the direct assertion of Theorem~\ref{main}]
Suppose \eqref{finite} fails along infinitely many stages for a fixed $\eta>0$. Pass to a fixed support, delete zero entries and relabel so $|x_1|=H$. We retain the notation $h$ for its size. A single nonzero entry is impossible since $\theta_j\to\Theta>0$. On a subsequence
\[
 \frac{\log |x_i|}{\log p}\to\lambda_i\in[0,\mu_i],\qquad
 \lambda_1=\max_i\lambda_i,\qquad
 \log|F_x(\theta_j)|\le-\left(\eta+\sum_{i>1}\lambda_i\right)\log p+o(\log p).
\]
The last inequality uses the exact product $B/H$.

Fix a block length $L$ to be chosen below, with $n=j-L+1$ and the notation of Section~\ref{arithmetic}. The finite identity gives
\[
 \theta_j=C_j Z(y),\qquad C_j=\frac{X_n}{N_n^2},\qquad
 \log p=QM+o(1).
\]
The numerator and denominator of $C_j$ in lowest terms have logarithms $O_{A,T}(M)$ uniformly in $L$, since $\log T_i=3^i\log A+o(1)$ and $\sum_{i<n}3^i<3^n/2$.

If $C_j=u/v$ and $E=\max_i|e_i|$, then $D_j=(uv)^E$ clears all powers in $z_i=D_j C_j^{e_i}x_i$. Both $\log D_j$ and $\log(D_j C_j^{e_i})$ are bounded above by $C M$ for a fixed $C>0$ independent of $L$. In particular $\log\max_i|z_i|=O_L(M)$. The first transformed entry is $D_jF_x(\theta_j)/Z(y)^{e_1}$ and $Z(y)\to1$. Therefore \eqref{bounds} holds with
\[
 c_i=\lceil Q\lambda_i+C\rceil\quad(i>1),\qquad
 c_1=\left\lceil-Q\left(\eta+\sum_{i>1}\lambda_i\right)+C\right\rceil .
\]
Choose $\omega=h+1$. For all sufficiently large fixed $L$ the shifted costs $c'_i=c_i+\omega$ have nonpositive sum and $c'_1\le0$, since their sum is at most $-Q\eta+h(C+1+\omega)$. For the auxiliary costs $b^*$ of Proposition~\ref{upper} formed from $c'$,
\[
 \Lin_J(b^*)\le Q\Lin_J(\lambda)+(|J|-1)(C+1+\omega)
 \le Q\Lin_J(\mu)+(|J|-1)(C+1+\omega)<Qd_J
\]
for $|J|\ge2$. If $1\in J$, a maximum of each of $b^*$ and $\lambda$ occurs at $1$. For the comparison with $\mu$ use coordinatewise monotonicity of $\Lin_J$. There are only finitely many strict margins in \eqref{region}.

Fix this $L$ before making the selection for $(y,z)$ and before choosing any quotient bases. Proposition~\ref{lower} gives a space of rank $r\ge1$ with $\D_c(V)\ge0$. But $\D_{c'}(V)=\D_c(V)+r\omega>r(h-r)/2$, contrary to Proposition~\ref{upper}.
\end{proof}

\subsection{Products with varying exponents}
The preceding proof does not require the limit coordinates to be powers of a single number. In fact, the sufficient coefficient inequalities at a finite stage can be read off from the exponents at that stage alone.

\begin{theorem}\label{vary}
Let $a_{ij}$ be uniformly bounded integers, $1\le i\le h$, such that for all sufficiently large $j$,
\[
       |a_{ij}-a_{\ell j}|\ge2\qquad(i\ne\ell).
\]
Put $\xi_{i,n}=\prod_{j=1}^n U_j^{a_{ij}}$ and $\xi_i=\prod_{j\ge1}U_j^{a_{ij}}$. Fix $\mu_i\ge0$ and $\eta>0$. At every sufficiently large $n$ for which
\[
 \Lin_J(\mu)<\max_{i\in J}a_{in}-\min_{i\in J}a_{in}
                  \qquad (|J|\ge2),
\]
we have, simultaneously for all $0\ne x\in\Z^h$ with $|x_i|\le X_n^{\mu_i}$,
\begin{equation}\label{varfinite}
 \frac BH\left|\sum_i x_i\xi_{i,n}\right|\ge X_n^{-\eta}.
\end{equation}
In particular, put $k_n=\min_{i\ne\ell}|a_{in}-a_{\ell n}|$. For every $\epsilon>0$, \eqref{varfinite} holds throughout $1\le H\le X_n^{k_n-\epsilon}$ at all sufficiently large stages. For every $\epsilon>0$ and all sufficiently large $H$,
\[
             \frac BH\left|\sum_i x_i\xi_i\right|\ge H^{-\epsilon}.
\]
\end{theorem}
\begin{proof}
Lemma~\ref{tail} gives convergence to positive limits since the exponents are bounded. Suppose \eqref{varfinite} fails infinitely often. As in the proof of Theorem~\ref{main}, pass to a fixed support of size at least two with $|x_1|=H$. Pass also to a fixed final column $e_i=a_{in}$, which is possible by boundedness. With $X_n$ replacing $p$, take the limits $\lambda_i$ as before. The assumed loss is now $X_n^{-\eta}$.

Fix $L$ and start the block at $m=n-L+1$, so $M=\log X_m$ and $\log X_n=QM$. The products through $m-1$ can be written $b_i/D$ with positive integers $b_i,D\le\exp(CM)$ for a constant $C$ independent of $L$. Indeed, if $|a_{ij}|\le E$ and $U_j=u_j/v_j$ in lowest terms, one may take $D=\prod_{j<m}(u_jv_j)^E$, since $\log(u_jv_j)=O(3^j)$. On a further subsequence the full block of exponents is fixed. Use
\[
        z_i=b_i x_i,\qquad v_i(Y)=\prod_{\nu<L} Y_\nu^{a_{i,m+\nu}}.
\]
The first transformed entry is $D\sum_i x_i\xi_{i,n}/v_1(y)$, where $v_1(y)\to1$. The same integer costs as above therefore satisfy \eqref{bounds}. Their shifts by $h+1$ satisfy Proposition~\ref{upper} once $L$ is large, because the strict margins depend only on the fixed final column. Choose this $L$ before extracting the block. Separation in the earlier columns now gives the same contradiction with Proposition~\ref{lower}.

For each of the finitely many possible final gaps $k_n$, take $\mu_i=\max(0,k_n-\epsilon)$. The spread on $J$ is at least $k_n(|J|-1)$, so the maximum of the finitely many stage thresholds works. Finally take the least $n$ with $X_{n+1}\ge H^{2h+2}$. Then $H\le X_n$ and, for large $H$, $X_n<H^{2h+2}$. Thus the common bound applies with a margin of one since $k_n\ge2$. Truncation changes the weighted absolute value by at most
\[
 O\bigl(H^h X_{n+1}^{-1+o(1)}\bigr)=O(H^{-2}),
\]
by summing the bounds on $|\log U_j|$ as in Lemma~\ref{tail}. Apply \eqref{varfinite} with $(2h+2)\eta<\min(1,\epsilon)$ to conclude.
\end{proof}

\section{Box counts}\label{counting}
Write $\|u\|$ for the distance to the nearest integer. For $b\in\Z^s$ put $R(b)=\prod_i\max(1,|b_i|)$ and $\alpha(t)=(t^{r_1},\ldots,t^{r_s})$.
For each fixed $0<\sigma<k$, each $\gamma>0$ and all large $j$,
\begin{equation}\label{frequency}
 \|b\cdot\alpha(\theta_j)\|R(b)\ge p^{-\gamma}
 \qquad (0<|b|_\infty\le p^{k-\sigma}).
\end{equation}
Indeed append the negative of a nearest integer as the coefficient of exponent $0$. Its absolute value is at most $C|b|_\infty$ since $\theta_j$ stays in a compact subinterval of $(0,\infty)$. For large $p$ the augmented height is at most $p^{k-\sigma/2}$, and $B/H\le R(b)$. Apply Theorem~\ref{main} with gap loss $\sigma/2$. With $\Theta$ in place of $\theta_j$ we likewise have, for every $\gamma>0$ and sufficiently large $U$,
\begin{equation}\label{freqinf}
 \|b\cdot\alpha(\Theta)\|R(b)\ge U^{-\gamma}
 \qquad (0<|b|_\infty\le U).
\end{equation}
Use Theorem~\ref{limit} with loss $\gamma/2$ when the height exceeds its threshold. The finitely many remaining nonzero frequencies have positive distances by rational independence.

Taking $U=|b|_\infty\le R(b)$ in \eqref{freqinf} and adjusting a constant for bounded frequencies gives $\|b\cdot\alpha(\Theta)\|R(b)^{1+\gamma}\gg_\gamma 1$ for $b\ne0$. This is the type-one case of Niederreiter \cite[Definition~3 and Lemma~6]{Nied}, which gives normalized discrepancy $O_\eta(N^{-1+\eta})$. Multiplying by $N$ and translating the orbit \cite[Lemma~1 with $B=1$]{Nied} yields the limit assertion of Theorem~\ref{boxes}. The rational rotations admit exact resonances at high frequencies. We give a common proof using only separation up to twice the frequency cutoff.

\begin{lemma}\label{spacing}
Let $K\ge2$ be an integer and suppose $\|b\cdot\alpha\|R(b)\ge\lambda>0$ for $0<|b|_\infty\le 2K$. Then
\[
 \sum_{0<|b|_\infty\le K}\frac{1}{R(b)\|b\cdot\alpha\|}
       \ll_s \lambda^{-1}(\log(2K))^{s+1}.
\]
\end{lemma}
\begin{proof}
Split each coordinate into zero, with $B_i=1$, or $B_i/2\le|b_i|<B_i$ with dyadic $B_i\ge2$. In one block put $B_*=\prod_i B_i$. We have $R(b)\ge2^{-s}B_*$ and $R(b-b')\le2^sB_*$. The points on the circle in this block are separated from each other and from zero by at least $\lambda/(2^sB_*)$, using the hypothesis also on the differences. On each side of zero the $\ell$th point in order of distance is at least $\ell\lambda/(2^s B_*)$ away. Sum the harmonic series up to at most $(2K+1)^s$ points and then sum over $O_s((\log(2K))^s)$ blocks.
\end{proof}

\begin{lemma}\label{smoothing}
Let $m\ge0$, $K\ge1$ be integers, $u>0$ and $Ku\ge1$. For a rotation by $\alpha\in\R^s$ over $N$ consecutive integers the absolute box error is at most
\[
 Ns\left(3u+\frac{3(m+1)^{2m+1}}{(Ku)^{2m}}\right)
   +\sum_{0<|b|_\infty\le K}
      \frac{\min(N,\|b\cdot\alpha\|^{-1})}{R(b)} .
\]
A reciprocal at zero is interpreted as infinity.
\end{lemma}
\begin{proof}
Write $e(x)=\exp(2\pi i x)$, $Q=2K+1$ and $D=1+\fl{K/(m+1)}$. Set
\[
 S_D(x)=\sum_{\ell=0}^{D-1}e(\ell x),\qquad G(x)=|S_D(x)|^{2(m+1)}.
\]
The degree of $G$ is at most $K$. Thus $\sum_{j=0}^{Q-1}G(x-j/Q)$ is constant, say $A_0=Q\widehat G(0)\ge G(0)=D^{2m+2}$. Similarly $\sum_{j=0}^{Q-1}|S_D(x-j/Q)|^2=QD$. Keeping this last quadratic factor intact and bounding the other $m$ by the geometric sum estimate gives
\[
 \frac1{A_0}\sum_{\substack{0\le j<Q\\\|x-j/Q\|\ge u}}G(x-j/Q)
 \le \frac{QD\,u^{-2m}}{D^{2m+2}}
 \le \frac{3(m+1)^{2m+1}}{(Ku)^{2m}}=:E .
\]

For an interval $[a,b)$ take $f(x)=A_0^{-1}\sum_{j=0}^{L-1}G(x-t-j/Q)$.
For the upper approximation take $t=a-u$ and $L=\min(Q,\lceil Q(b-a+2u)\rceil)$. For the lower one take $t=a+u$ and $L=\max(0,\lceil Q(b-a-2u)\rceil)$. Both functions take values in $[0,1]$. In the first case each omitted grid point is at circle distance at least $u$ from any point inside the interval. In the second case each retained grid point is that far from any point outside it. Thus $f_- - E\le\mathbf1_{[a,b)}\le f_+ + E$, including at the endpoints.

The means $L/Q$ differ from $b-a$ by at most $3u$ since $1/Q\le u$. For $0<|n|\le K$, $|\widehat G(n)|\le A_0/Q$ and the geometric sum in the translate index is bounded by $Q/|n|$. Hence $|\widehat f(n)|\le 1/|n|$. Multiplying the approximations over coordinates costs at most $sE$ pointwise, by telescoping the products of $[0,1]$-valued factors. The constant terms differ from the volume by at most $3su$, and the other coefficients are bounded by $1/R(b)$. Summing along the orbit gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{boxes}]
Choose $0<\sigma<\min(k/3,\eta/3)$ and $2m\sigma>k$. Set $K=\fl{p^{k-\sigma}/4}$, $u=p^\sigma/K$. The first two terms of Lemma~\ref{smoothing} are $O(p^{2\sigma}+1)$. Since $2K\le p^{k-\sigma}$, Lemma~\ref{spacing} and \eqref{frequency} with $\gamma=\eta/2$ bound the final term by $O(p^{\eta/2}(\log p)^{s+1})$. For the limit take $K=N$, $u=N^{-1+\sigma'}$ with $0<\sigma'<\min(1/2,\eta)$ and $2m\sigma'>1$. Use \eqref{freqinf} with $U=2N$ and $\gamma=\eta/2$. These choices apply once the respective parameters are large. The bounded remaining cases follow from the trivial error $N$.
\end{proof}

\section{Formal verification and scope}\label{verification}
The proofs of Theorems~\ref{main}, \ref{limit}, \ref{boxes} and~\ref{vary} are in the \href{\repo}{Lean 4 library}. The formalization indexes the factors from zero. The root package uses Lean 4.36.0 for the elementary and analytic arguments. The current \href{https://github.com/ixixi/floor-product-approximation/tree/paper-20261224/adelic}{\code{adelic} package} uses Lean 4.35.0-rc3 with pinned versions of \href{https://github.com/rwst/Subspace-Theorems/tree/e345643c2531c6902c38d316c3490f5b55b182cc}{Subspace-Theorems} (\code{e345643}) and \href{https://github.com/ixixi/rational-power-floor-rigidity/tree/5094f5cf82f4e9bf5b71f3067a2413ec69470205}{rational-power-floor-rigidity} (\code{5094f5c}, companion paper \href{https://doi.org/10.5281/zenodo.25584540}{doi:10.5281/zenodo.25584540}). It compiles the shared modules with its own toolchain. The declarations below are in the namespace \code{FloorProduct}.

\paragraph{Arithmetic and geometry.}
The theorem \code{block\_nonvanishing} gives Lemma~\ref{generic}. The Lean proof encodes eventual relations using an ultrafilter. In the namespace \code{Rank}, \code{pivot\_ideals} proves Lemma~\ref{gcd}, and \code{ideal\_bound} gives \eqref{two}. The theorem \code{asymptotic\_block\_bound} proves Proposition~\ref{lower} with the $o(M)$ errors at the real place. The formalization constructs both weighted families and applies the Subspace Theorem to their common span. The proof of \code{Geometry.profile\_bound} gives Proposition~\ref{upper} for the general exponent array.

\paragraph{From blocks to products.}
The theorem \code{finite\_estimates} combines the bounds. The formal proof rounds costs on a fixed grid in place of taking limits of logarithms. The file \code{adelic/Paper.lean} gives \code{rational\_boxes}, \code{rational\_converse} and \code{rational\_region}, including the two relative interiors. The real-base converse, including the fixed enlargement at equality, is \code{box\_converse}. The declaration \code{floor\_finite\_sharp} includes the obstruction at every stage. The theorems \code{rational\_limit} and \code{rational\_discrepancy} give the polynomial exponents and both box errors. The latter uses the finite Fourier grid in \code{smoothing}. For Theorem~\ref{vary}, \code{Varying.last\_box} and \code{Varying.last\_gap} give the finite bounds on the scale $X_n$. The limit assertion is in \code{Varying.all\_estimates}.

\paragraph{Acknowledgements and use of AI.}
The research notes supplied for this project contained the coefficient condition for floors and the differential argument. OpenAI Codex was used to develop and check the arguments, extend them to perturbations, compare cited results, revise the English text and write and run the Lean proofs. A comment from Gemini prompted the clarification about the common finite-place basis in Section~\ref{arithmetic}. The computational checks do not imply independent human review.

\end{document}